\documentclass[11pt]{article}
\usepackage[margin=1in,letterpaper]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\usepackage{longtable,booktabs,array}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\title{Near-projective links and the lower bound $C(17,9,5)\ge66$}
\author{Eric Dwares}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that a covering of all five-subsets of a seventeen-point set by
nine-subsets needs at least 66 blocks. The key is a classification of
triple coverings on fifteen points by at most seventeen seven-subsets.
Their near-projective structure forces at least 27 affine hyperplanes in
any quadruple covering on sixteen points with 34 eight-subsets. A
weighted incidence argument excludes 65 blocks on seventeen points.
The proof uses no computer enumeration. Recursion gives lower bounds
119, 206 and 344 at $(18,10,6)$, $(19,11,7)$ and $(20,12,8)$.
\end{abstract}

\section{Introduction}
A $(v,k,t)$ covering is a multiset of $k$-subsets, called blocks or rows, of a
$v$-point set such that each $t$-subset occurs in at least one block.
Write $C(v,k,t)$ for the minimum size. Degrees count block occurrences.
The link at a point consists of the blocks containing it, with that point
deleted. We use the usual incidence recursion of Sch\"onheim \cite{S},
\[
 C(v,k,t)\ge\left\lceil\frac{v}{k} C(v-1,k-1,t-1)\right\rceil.
\]

\begin{theorem}\label{main}
\[
\begin{aligned}
 C(17,9,5)&\ge66, & C(18,10,6)&\ge119,\\
 C(19,11,7)&\ge206, & C(20,12,8)&\ge344 .
\end{aligned}
\]
\end{theorem}

Our earlier affine argument \cite{D} gave $C(17,9,5)\ge61$.
The new bound strengthens that result by five. The lower entries
in the November 2026 La Jolla snapshot \cite{LJ} were 59, 107, 185 and
309 at the four respective parameters. The last three new bounds
follow by recursion from 66. They are lower bounds only.
In the literature checked through 27 December 2026, we found no
earlier lower bound matching these four values.

The classical affine construction is discussed by Gordon, Kuperberg
and Patashnik \cite{GKP}. The minimum-link approach is used by Gippini
Requeijo \cite{G}, and the repeated-support classification at a point of
minimum degree is related to Hall, Horsley and Stinson \cite{HHS}.
The new steps are the seventeen-block projective classification, the
agreement of the resulting local systems on sixteen points, and the
weighted exclusion of 65 blocks. Related work on several binary affine
groups appears in Castro Puertas \cite{C} and Morello \cite{M}.
Our argument concerns one affine space and uses no multi-group
construction theorem.

Section 2 proves the projective classification, by considering light
points (points of degree seven) and the small residual coverings they
force. Section 3 combines these local classifications into an affine
system. Section 4 proves Theorem~\ref{main} using the row weight bounds
established in Section 5.

\section{The seventeen-block classification}
\begin{proposition}\label{projective}
For every covering of triples on 15 points by at most 17 seven-sets, repetitions allowed, there is a labelling in which the covering has either all 15 projective planes of \(\mathrm{PG}(3,2)\), or 14 of the 15 plus three rows each differing from the missing plane in one point. In the latter case the three omitted points are distinct and collinear in that plane.
\end{proposition}
A plane here consists of the seven nonzero vectors in a three-dimensional subspace of the four-dimensional binary vector space. We work throughout over $\mathbb F_2$.
\subsection{Geometry at a light point}\label{geometry-at-a-light-point}

Every pair occurs at least three times to cover the 13 choices of third point, five per row. Every point occurs at least seven times by counting 14 pairs at that point, each at least three times, six per row. This also forces at least 15 rows in total. Pad to 17 by repeating a row if necessary. The incidence sum is 119, so some point has degree seven. Call points of degree seven light.

After deleting that point from its seven rows, each of the 14 others occurs exactly three times by the pair floor. For the 91 pairs among these 14 points let \(h\) be their counts within these rows. For the 21 pairs of these rows let \(r\) be their intersection sizes after deletion. All \(h\) lie between one and three. We have \(\sum(h-1)=7\cdot15-91=14\) and \(\sum r=14\cdot3=42\). Hence

\[21\le \sum\binom r2=\sum\binom h2\le\tfrac32\sum(h-1)=21.\]

Equality gives \(r=2\) and \(h\) equal to one or three throughout. The two points at the intersection of any two rows therefore have identical three-row supports. Each class of identical supports has size exactly two. On these seven classes each row is a triple and each pair of classes lies in one triple. This is the Fano plane. Indeed, choose three noncollinear points and label them by basis vectors. The third points on the three joining lines get the pair sums, and the last point gets the sum of all three. The pair property forces the other four lines. Thus the seven rows through the chosen point form a doubled Fano plane after deleting that point.

With light point \(y\), label each other point \((t,e)\) with \(t\) a nonzero three-bit vector and \(e\) a bit distinguishing the pair. Put \(y\) = \((0,1)\). The seven rows at \(y\) are the planes through \(y\). The other eight projective planes select \(e=L(t)\) for the eight linear forms \(L\). Switching representatives independently permits any common translate of these eight words. A selection of one from every pair is a transversal.

For a second point \(z\) and its partner \(x\) at \(y\), the three common rows are the line \(\{x,y,z\}\) together with one of three groups of four, denoted \(G\),\(H\),\(K\). In each group the original two pairs partition it into sides. The four rows containing \(y\) alone of the three line points choose sides with fixed parity, one in each group, by the Fano description. Call four such selections a canonical family.

Four six-sets covering all pairs between the groups have this form. Each vertex needs two appearances, so all have two. On the four row indices consider the three ways to split the indices into two opposite edges. Opposite edges occur equally often as vertex supports by equal row sizes. Across groups no two supports are disjoint, so each used split belongs to a single group. Each group gets one split with two copies of each edge, giving the assertion.

Suppose canonical families at \(y\),\(z\) use different partitions in every group. Label the four vertices in each group by two bits \((a,b)\) from those partitions, choosing side names so both parity sums are zero. The sixteen transverse triples (one point per group) still needed after these families have both sums one. Two points determine the third. Any further seven-set covers at most four of them by multiplying its two smallest group counts. The four prescribed \(x\)-planes take \(x\) and one pair per group with sum zero on \(a+b\). Together these are precisely the projective planes. Indeed use a two-space for the line with \(y\),\(z\),\(x\) the nonzero kernel points of a,\(b\),\(a+b\) respectively. Use a second two-space whose nonzero labels index the groups. A plane meeting the line in one point has the relevant bit equal to a linear function on those three labels.

Call the \(a+b\) pairs opposite pairs. Each must occur with every one of the eight points in the other groups in the remaining rows, since it is separated by both earlier partitions. This requirement applies to any pair separated by both even if the two partitions coincide. Every pair between groups must also occur with \(x\).

\subsection{Thirteen planes suffice}\label{thirteen-planes-suffice}

Suppose thirteen distinct planes of one geometry are present and two \(P\),\(Q\) absent. Every noncollinear triple of either must occur among the four remaining rows, since it spans just that plane. Call a row near a plane if their intersection has size six.

Each point of \(P\) must occur in at least two remaining rows, since every pair on \(P\) extends to a noncollinear triple there. If it occurs in just two, choose any missed point of \(P\) from each of these rows. The choices must be distinct and collinear with the given point, since otherwise the resulting set extends to a missed noncollinear triple. Fixing either choice forces the other. Both rows are near \(P\), and this pair of rows determines the original point uniquely.

Thus \(P\) needs at least 21 incidences if at most one row is near it and at least 20 if exactly two are near. The same holds for \(Q\). A row near \(P\) meets \(Q\) in at most four, since the planes share a line of three points. Three or more rows near \(P\) would give \(Q\) at most 18 incidences when at most one row is near \(Q\). This is impossible. The four rows give at most \(4(7+3)=40\) incidences in the two planes combined. Equality requires two near each and all four containing their common line. The two rows near \(P\) omit different points outside that line: if both omitted the same point, its only two occurrences would be in the rows near \(Q\), contradicting the degree-two argument because neither of those rows is near \(P\). Neither of the other two contains both, since each contains just one point of \(P\) outside the line. This misses a required pair.

When one plane is absent, any noncollinear triple on it must be covered among the three remaining rows. Choose a point missed on that plane by each such row. They must be distinct and collinear, since otherwise they extend to a noncollinear triple. Fixing the choices in any two rows forces the third choice uniquely, proving the assertion. In particular the defective case consists of 17 distinct rows, so it cannot arise after padding by repetitions. In the complete case removing padding preserves the full projective system.

\subsection{Two or more light points}\label{two-or-more-light-points}

Use light points \(y\),\(z\) in Section 2.1. Both have the same third point \(x\) on their common line, by intersection of the three common rows. Their two canonical families leave six rows \(R\). Let \(h\) count the rows of \(R\) containing \(x\). Then \(4\le h\le6\). Each group vertex has already occurred five times, so occurs at least twice in \(R\). All degrees in this section refer to \(R\).

If \(h=4\) the four \(x\)-rows are canonical. If any two of the three partitions in a group coincide, two disjoint pairs there are separated by all three. Indeed there are three possible perfect matchings of a four-set. Any matching unused by the three partitions supplies such a pair of edges. Both edges must be in both leftover rows to see their eight exterior points. This leaves only six exterior slots. Thus all partitions differ, and the \(x\)-family has the prescribed parity, since otherwise two rows would have to cover sixteen transverse triples. This argument uses only that all three families are canonical and two further rows remain.

Assume \(h\ge5\). A degree-two vertex \(u\) needs \(x\) on both its rows to see all eight exterior points with \(x\). Both rows must also contain each mate separated from \(u\) by both partitions. Consequently there is exactly one such mate \(v\), and the two rows take \(u\),\(v\),\(x\) and four exterior points each, partitioning the exterior.

A group with coincident partitions has no degree-two vertex and has at least two vertices of degree at least four. Indeed suppose three have degree three. The separated pairs form a four-cycle. For an edge between degree-three vertices, if they share only two rows, each endpoint's other neighbor must appear in at least one of those two rows, since each edge needs at least two rows. At least one of the two rows contains \(x\), so the exterior gets at most \(14-4-2-1=7\) slots after accounting for the two copies of the edge, the two other neighbors and \(x\). Thus the three vertices share identical supports, as the cycle on them induces a path. The fourth vertex has to meet them on at least two of those rows. Two such rows with the whole group cannot cover eight exterior points, and even three supply at most seven exterior slots.

Suppose some \(u\) has degree two. In the partition of its exterior just obtained, every separated pair in either exterior group stays together, by its required triple with \(u\). If one exterior group has coincident partitions it must stay together in its entirety, hence so must the other. If the other uses different partitions, a transverse triple with \(u\) missed by the first two families exists. Indeed choose any point of the coincident group and set both bits of the remaining point to violate the two parity equations. Such a triple is impossible in the two rows. If both exterior groups have coincident partitions, their degree sum is at least 28. Since \(R\) supplies at most 37 group incidences, at least three vertices of \(u\)'s group have degree two. In that group the partitions differ, so at least one of these three admits a missed transverse triple. To see this, fix side labels common to the two partitions in each exterior group. The two parity violations require a prescribed sum of these labels, with the two required values agreeing at exactly two of the four vertices of \(u\)'s group. Apply the same contradiction there.

We may thus use the bit labels of Section 2.1 when a degree-two vertex exists. For each point of \(H\) there is a unique point of \(K\) making a still required transverse triple with \(u\). This matching pairs each opposite pair of \(H\) with one opposite pair of \(K\). Together with the opposite pairs this gives two connected four-sets, each necessarily kept together. The two rows are therefore the two prescribed \(x\)-planes through \(u\). Together with the eleven fixed planes this suffices by Section 2.2.

\subsubsection{All group degrees at least three}\label{all-group-degrees-at-least-three}

All twelve degrees are three except possibly one four. Hence all partitions differ. Call a vertex of degree three ordinary. Suppose an opposite pair \(u\),\(v\) in \(G\) of ordinary vertices shares just two rows \(S\),\(T\). Their exterior consists of two four-sets as above. Within each four-set the triples required with \(u\) use the two opposite pairs and a matching across them, forming a four-cycle. For \(v\) the matching reverses, so the union of the two cycles is the complete graph. Denote the third rows of \(u\) and \(v\) by \(U\) and \(V\) respectively.

If \(S\),\(T\) both contain \(x\), they partition the exterior into fours. If both four-sets split, each cycle has crossing edges using at least three vertices per four-set. Hence \(U\),\(V\) each need six exterior points, impossible since at least one also contains \(x\). Thus \(S\),\(T\) are the two prescribed planes, as desired.

Otherwise let \(T\) omit \(x\). The exterior part of \(S\) has size three or four. Both \(U\),\(V\) contain \(x\) and must contain every exterior point outside \(S\). If \(S\) takes \(j\) exterior points, each of \(U\) and \(V\) has at most \(7-2-(8-j)=j-3\) free positions. If \(j=3\) then \(T\) takes the other five. There is a split four-set and no way to cover the crossing edges of its cycles. Suppose \(S\) takes four and both four-sets split. There is at most one shared exterior point of \(S\) and \(T\). In a four-set with no overlap, each cycle needs at least one \(S\)-point on its third row, exhausting the single spare position on each of \(U\),\(V\). In the other four-set all crossing edges must therefore occur in \(T\). Their union across the cycles contains every crossing pair. Thus \(T\) contains all \(S\)-points there, so there is just one. In the first four-set there are then three \(S\)-points and each cycle needs two of them on its third row, a contradiction.

Consequently \(S\) takes an entire four-set. Its complementary four-set is in \(T\),\(U\),\(V\). Take an ordinary vertex of its \(H\)-pair. These are its only rows. That pair still needs the two points of \(G\) other than \(u\),\(v\) and the two points of \(K\) outside this four-set. There is at most one slot for them in each row, impossible.

Finally, if no such ordinary pair shares just two rows, the members of every wholly ordinary opposite pair have identical supports. In the possible exceptional pair the two members agree on every \(x\)-row by evenness of its six group slots. The two supports can then differ only on the unique row without \(x\). The larger contains the smaller. Keep the ordinary member as representative. Each required transverse triple of representatives forces the three entire pairs in a common row, since the exceptional member of degree four contains the ordinary member's support. For each of the four prescribed choices of three pairs, choose an endpoint in the first pair, starting with the ordinary endpoint of the exceptional pair if selected. Choose an endpoint of a second pair freely. The two odd-sum equations determine the third endpoint, which is in the prescribed pair by even \(a+b\) parity. No row can contain two choices. At most one row lacks \(x\), so at least three prescribed planes occur. Section 2.2 applies again.

\subsection{Five rows covering pairs between three groups}\label{five-rows-covering-pairs-between-three-groups}

Here is the local fact needed when \(y\) is the sole light point. Let five rows of size five or six cover all pairs between three groups of four. Specify one row \(r\) of size five. Up to naming the groups the following alternatives suffice.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Deleting \(r\) leaves four canonical rows.
\item
  The other four rows have size six. The row \(r\) has group counts \((3,2,0)\), and the fourth point of the first group never occurs with any of its three companions.
\item
  Write \(G=\{u,w,p,q\}\). The row \(r\) contains \(u\) and a set \(A\) of two points each from \(H\),\(K\). Write \(B\) for the other four points of \(H\),\(K\). A second row contains \(u\),\(w\) and \(B\). Two rows contain \(p\),\(q\) and respectively the two halves formed by joining A in one group to \(B\) in the other. The last row contains \(w\) and A, with at most one extra point from \(B\) or \(\{p,q\}\).
\end{enumerate}

Every vertex occurs at least twice since it needs eight neighbors. First suppose all occur twice or more after deleting \(r\). All then occur twice and the four rows have size six. As in Section 2.1 the two opposite edges of each split have equal multiplicity \(m\), with the three multiplicities summing to six. A split confined to one group has \(m\le2\). A split using more groups requires at least \(m+1\) vertices in \(r\), since opposite edges in different groups force both their vertices into \(r\). Indeed if both sides use multiple groups all \(2m\) vertices are forced, and if one side is monochromatic all its \(m\) vertices and at least one opposite are forced.

Three mixed splits would force at least \(6+3\) vertices into \(r\). Exactly two mixed splits would need at least \((6-2)+2=6\) vertices in \(r\). If none is mixed the rows are canonical. With just one, some group is untouched by the other two splits, so the mixed split contains its four vertices and at least one other, giving \(m\ge3\). One side must be monochromatic, say in \(G\). If \(k\) vertices on the other side are outside \(G\), then \(m+k\le5\) and \(2m-k\le4\). Hence \(m=3,\ k=2\). The two outsiders are in the same group by evenness of the pure split sizes. This gives alternative 2.

Otherwise \(u\) in \(G\) occurs only on \(r\) and one other row \(s\). Together these must see the eight points of \(H\),\(K\), called exterior points. There is room for at most one further \(G\) incidence. We use the following fact on the last three rows. When all edges between two nonempty sets are needed, if each set has a vertex occurring just once there, both of these vertices and all their neighbors must occur together in one row. Thus a complete bipartite graph too large for a row forces one entire side to repeat.

If neither \(r\) nor \(s\) takes another \(G\) point, the remaining three \(G\) points must each meet the whole exterior on the last three rows. Each needs at least two appearances. There are at most twelve exterior slots, so at least four exterior points occur just once there. Every such point needs all three \(G\) points on its row. At least two rows therefore contain all three. They hold at most six exterior points together, so the third has a point exclusive to it and also contains all three. The exterior capacities are now 3,3,3, allowing at most one repeat. If \(s\) has size six the exterior portions exclusive to \(r\) and \(s\) have sizes three and four with one shared point. If \(s\) has size five they each have four with no shared point. In either case one group contains at least two points exclusive to \(r\), so the other group contains at least two exclusive to \(s\). Their complete bipartite graph cannot fit, a contradiction.

Thus exactly one further \(G\) point \(w\) occurs between \(r\) and \(s\). The exterior parts are disjoint. Let \(A\) be the part on the row without \(w\) and \(B\) the other. Then \(|A|\) is four or five. On the last three rows \(w\) needs all \(A\) and \(p\),\(q\) each need the whole exterior. Also all pairs between \(A\) and \(B\) in different groups are needed. If \(A\) has counts \(a\),\(b\) in \(H\),\(K\), these graphs have side sizes \((a,4-b)\) and \((b,4-a)\). For \(|A|=5\) at least one contains a complete 3 by 2 graph. For \(|A|=4\) we have two complete 2 by 2 graphs or one graph containing a complete 3 by 3.

Each of \(p\),\(q\) occurs at least twice on these rows.

\begin{itemize}
\tightlist
\item
  Suppose both occur twice on different supports. Their shared row holds at most four exterior points, and all exterior points absent there must occur on both other rows. Fewer than three would require at least six exterior points together with \(p\) or \(q\) on each other row. If it takes only three, the other two rows are full with five exterior points each, leaving \(w\) unable to meet \(A\). Hence it takes four. Now \(w\) can occur only on the other rows, where its presence forces exactly the complementary four exterior points. These must be \(A\). At most one \(B\) point can meet \(A\), impossible by the required graphs.
\item
  Suppose both occur three times. Then \(w\) needs at least two rows. The exterior capacities are at most 3,3,4 so there are at most two repeats beyond the first appearances. A complete 3 by 3 is impossible. For \(|A|=5\) choose the required complete 3 by 2 with three \(A\) points. Both \(B\) vertices must repeat. The three \(A\) vertices occur once each and need \(w\) and both \(B\) vertices. Only two rows can hold \(w\) if two repeats are used, with room for one such A vertex each. For two complete 2 by 2 graphs, \(w\) cannot occur three times since that allows at most one repeat and each graph exceeds capacity three. The two \(w\)-rows hold at most two \(B\) vertices in total. At least two \(B\) vertices occur exclusively on the third row. They require their \(A\) neighbors there, who must repeat to meet \(w\). This forces exactly one full component on that row, using both repeats, and the other cannot fit.
\item
  Otherwise two rows contain both \(p\),\(q\). Since at least one of them occurs only twice, these rows partition the exterior into fours. The third contains \(w\) and all \(A\), and at most one extra. If \(|A|=5\) a complete 3 by 2 must fit in a single four, impossible. If \(|A|=4\) a complete 3 by 3 would still contain a complete 3 by 2 after ignoring one extra \(B\) point. So \(a=b=2\). Even if one \(B\) point is extra on the third row, the unaffected component fills one four, forcing the other four too. Since the row without \(w\) takes four exterior points plus \(u\), it is \(r\). This is alternative 3.
\end{itemize}

\subsection{Just one light point}\label{just-one-light-point}

Every other point has degree eight by the incidence sum, hence occurs five times in the ten rows avoiding \(y\). These rows must cover every choice of three points from three linearly independent classes \(t\), since the seven \(y\)-rows miss them.

\subsubsection{Some row takes both members of a class}\label{some-row-takes-both-members-of-a-class}

Use that class as \(\{x,z\}\) and the notation of Section 2.1. Suppose \(d\ge1\) of the ten rows take both. Then \(d\) take neither. For either member, its five rows with the class removed cover all cross-group pairs. Indeed adjoining a point from each of two different groups to that member gives three independent classes. Exactly \(d\) of its rows have size five after removal. Apply Section 2.4 to both families with the same short row \(r\). Thus \(d\le2\).

Any two points in one group from different original classes need all eight exterior points in these ten rows, since the two classes span exactly the line through the distinguished class. In particular they must occur together at least twice.

If \(d=2\), both families have alternative 3, with no extra point in the last row. The common short row \(r\) has group sizes 1,2,2. It identifies the singleton group \(G\) and fixes A in the other two groups, hence fixes \(B\) as well. In \(H\) every row of either family takes one of the same two sides. Of the two perfect matchings across these sides, at most one is the original class matching. The other supplies two disjoint pairs with members from different original classes. Both pairs must therefore occur in both rows avoiding the distinguished class, leaving only six slots for their eight exterior points.

Let \(d=1\), with unique row \(s\) taking neither member. In alternative 2 the point outside the three in the first group of \(r\) sees none of its group companions in that family. The other family is canonical after removing \(r\) or also of type 2, since \(r\) determines the profile. It can supply at most one companion. But two different companions each need two appearances with this point, and \(s\) alone cannot suffice.

If both families are of type 3, the singleton \(u\) of \(r\) in \(G\) occurs just twice in each family, including \(r\), giving at most four appearances even with \(s\). If just one has type 3 and the other is canonical after deleting \(r\), \(u\) sees only \(w\) on the exceptional side and one fixed companion on the canonical side. These companions must be different and both required, since \(s\) alone cannot supply a missing companion twice. Thus \(u\) and \(w\) can occur together only on the row taking \(B\) and possibly \(s\). Every member of A already occurs three times in the exceptional family and twice in the other family outside \(r\). None can be in \(s\), which prevents the required extensions.

This leaves two canonical families outside \(r\) and \(s\). Together with the family at \(y\) these give all fifteen planes by the \(h=4\) argument at the start of Section 2.3. That argument requires only the three families and two leftover rows.

\subsubsection{All ten rows are transversals}\label{all-ten-rows-are-transversals}

The seven binary columns are balanced. Every pair of columns takes each value pair at least twice by projecting on an independent third column. Thus the four counts are two 2s and two 3s with the larger entries on a diagonal. Give a pair sign + if the equal values are more frequent and \(-\) otherwise.

On every independent triple the ten projections give the full cube and two complementary words by balance. Thus the three pair signs have positive product. This holds on a line too, by multiplying the three triangle identities using one point off the line. Flipping columns according to their signs with one fixed column now makes every pair positive. On each independent triple the extra words are 000 and 111.

A cap is the complement of a Fano line. Every triple in it is independent. On its four coordinates subtract one occurrence each of 0000 and 1111, temporarily allowing signed counts. The counts at any two words differing in one bit sum to one by the triple projections. Hence counts are constant on each parity, with the two values summing to one. Both are nonnegative by looking at nonconstant words of both parities. Thus all nonconstant projections on this cap have one prescribed parity.

At least six rows have weight between two and five. Indeed three rows of weight at most one would give three copies of 000 on an independent triple outside their at most three occupied coordinates, and similarly for weight at least six. Call the six or more rows middle rows. Each is constant on at most one cap, since two caps intersect in two positions and together use six. Hence the cap parities of any two middle rows differ on at most two caps. But the caps are the supports of the nonzero linear forms \(L\), so the parity of a row on each cap is \(L\) applied to the sum of its occupied labels \(t\). Distinct sums would differ on four caps. Thus all middle rows have the same sum.

Every nonconstant triple projection on independent coordinates occurs only once. In particular no middle row repeats, since two differently valued positions extend to an independent triple. The difference of two middle rows has zero label sum. Its support is therefore a line, a cap, or the full set, by taking complements and using that all seven labels sum to zero. In the line case the rows agree on a cap. It must be constant by uniqueness of nonconstant triples. Both rows would need at least two positions opposite this constant among the three remaining positions, where they differ throughout. This is impossible. Complementary rows are also impossible since a third middle row would have distances adding to seven, each at least four.

All differences are consequently cap words, which are linear forms. The middle rows give at least six distinct transversals in one translate, hence at least thirteen projective planes in all. Section 2.2 finishes the proof.
\hfill$\square$
\section{Assembly on sixteen points}\label{assembly-on-sixteen-points}

Consider a \((16,8,4)\) covering with \(d\le34\) blocks. All point degrees are at least 15, by counting triples in the links as in Section 2.1. In particular \(d\ge30\). At least six points have degree at most 17, since 11 degrees of at least 18 would give at least 273 incidences. Call a point normal if its degree is at most 17. At each normal \(y\) use the projective input on its link, keeping \(y\) in the rows. This gives 15 prescribed rows of which either all occur (complete), with at most two extra rows, or one is missing (defective), with three extra rows. For a repeated prescribed row choose one occurrence as prescribed. In the defective case write \(H_y\) for the missing eight-set. Each of the three extras is obtained from \(H_y\) by one exchange, removing distinct points other than \(y\). Two prescribed rows through \(y\) meet in four points, so a prescribed row present at a defective point meets an extra there in at most five. Two extras there meet in at least six.

For any two normals \(y\),\(z\) compare the seven prescribed rows at each through the other. On deleting \(y\),\(z\) these are two doubled Fano planes. Such lists agreeing on at least five rows agree fully. Indeed the five rows distinguish the seven pairs (different Fano point columns differ in four positions among seven). On these classes the two missing lines are determined by their pair incidences, since the uncovered edges form two triangles meeting in one vertex.

Suppose \(y\) is defective and \(z\) belongs to \(H_y\). There are six present prescribed common rows at \(y\) plus at least two extras containing \(z\). These latter rows meet each other in at least six, hence at most one is prescribed at \(z\). If \(z\) were complete, it would have to use all six common prescribed rows and one of the extras to make seven. Uniqueness would then force the missing row \(H_y\) to be present. Thus \(z\) is defective. Both or all three of those extras are extras at \(z\), since the large intersections are impossible with a present prescribed row at a defective point. All six present prescribed common rows at \(y\) must then be the present prescribed common rows at \(z\), since there are at least six at \(z\). Consequently \(H_z\) = \(H_y\) and the prescriptions agree.

In the remaining case neither common list is missing a row. Both lists of seven lie among at most ten actual common rows. If there are at most nine they share at least five, as desired. With ten, \(y\) is defective and its three extras contain \(z\). Then \(z\) too is defective (a complete point has degree at most 17 with at most two extras beyond seven common prescribed rows). Its three extras must be the same, by the intersection argument above. Thus the common lists agree in all cases.

The complete prescriptions therefore assemble into one affine geometry. Fix a normal \(y\) as origin and one coordinate labelling of its projective system for all subsequent comparisons. For any other normal \(z\), the seven common rows identify the quotient by \(z\) (paired columns of the doubled Fano plane). Labellings agree up to a linear automorphism since Fano lines encode addition. In coordinates \((t,e)\) with \(z\) = \((0,1)\), the eight prescribed rows through \(y\) avoiding \(z\) have selectors \(e=L(t)\) on the nonzero classes \(t\), with \(L\) ranging over the linear forms. The eight through \(z\) avoiding \(y\) have selectors \(f+L\) for a fixed function \(f\), reflecting changes of representatives. For each third normal \(w\) in class \(t\), every selector difference \(D\) in the coset vanishing at \(t\) is realized by rows both containing \(w\). Indeed choose a linear selector \(L\) containing \(w\) and use \(L+D\) for the second selector. These rows are prescribed at \(w\) by common-list agreement, so they intersect in four points. Their difference has weight three. The coset \(f\) plus the linear forms is odd. Its eight possible cosets are represented by the all-ones word and the seven singletons. They are distinct because the difference of two such representatives has weight two or six, whereas the seven nonzero linear forms have weight four. A singleton must be supported at \(t\). Since there are at least six normals, two distinct such classes exist, forcing the all-ones coset. This gives precisely the affine rows. This reasoning uses the completed prescriptions even for absent rows.

Thus the prescriptions include all affine hyperplanes meeting the normals. There are at least 29 such hyperplanes (at least six normals span dimension at least three), and all 30 when there are more than eight normals. Write \(m\) for their count and \(q\) for the number absent. For each absent hyperplane there are three extra occurrences at one of its normal points differing by a single exchange. These are not affine, and cannot serve a second missing hyperplane since different hyperplanes intersect in at most four. Hence \(d\ge m+2q\) and at least \(m-q\) affine rows occur. In particular for \(d=34\) there are at least 27. For \(d\le33\) there are at least eight normals. With exactly eight, \(d=33\) and all normals have degree 15 by the incidence bound, so all 29 or more occur. With more than eight, \(m=30\), giving at least 29 for \(d=32\) or 33 and all 30 for \(d\le31\).

\section{Excluding 65 blocks}\label{excluding-65-blocks}

Suppose there is a \((17,9,5)\) covering of size at most 65 and pad it to 65 rows by repetitions. At a point of degree \(d\le34\) label the remaining points by the preceding geometry on the link. Use the following weighted count. The \(16\cdot15\cdot14\cdot12/24=1680\) affinely independent four-sets each need all eight extensions outside their span to make affine bases. A row after deleting the point, containing a given four-set, contributes weight 0,1,2,2,3,4 respectively for 0,1,2,3,4,5 points outside its span. The sum of the numbers of extensions contributed by rows containing a given four-set must be at least eight, even if some are counted more than once. The weights satisfy \(w(j)=\lceil 2j/3\rceil\). Thus each four-set needs at least \(\lceil 2\cdot8/3\rceil=6\) weight units. Total demand is 10080. An affine row contributes zero, and Section 5 gives at most 144 for any eight-set and 292 for any nine-set.

\begin{samepage}
For degrees 31 through 34 the preceding floor on affine rows gives the following bounds on the total weight.

\begin{center}\begin{tabular}{@{}rrr@{}}
\toprule
Degree & Affine rows guaranteed & Upper weight budget \\
\midrule
31 & 30 & 10072 \\
32 & 29 & 10068 \\
33 & 29 & 9920 \\
34 & 27 & 10060 \\
\bottomrule\end{tabular}\end{center}\end{samepage}

For example, at degree 34 the budget is \(31\cdot292+7\cdot144=10060\). All four budgets are below 10080. Thus every degree is 30 or at least 35. Since the sum is 585 there are at least two points of degree 30: with at most one such point the sum would be at least \(30+16\cdot35=590\).

Choose two such points \(x\),\(y\). Their links are complete affine systems. The 15 shared rows induce a common list of projective planes on the remaining 15 points, using the affine coordinates of the first link with the second point at zero. Every row containing just one of \(x\),\(y\) induces the complement of one of these planes. On the 15 nonzero binary vectors, 1848 five-sets contain no affine plane. Indeed all 2688 affine bases of the full space avoid planes (equivalently they have no four distinct entries summing to zero), and 840 contain the zero vector by transitivity. The full count is \(16\cdot15\cdot14\cdot12\cdot8\) divided by 120. Every plane here means an affine two-dimensional plane of size four when counting dependence. Both a projective seven-set and its eight-point complement lie in affine hyperplanes of size eight, so cannot contain any of these 1848 bases. Those bases must occur in the \(65-(30+30-15)=20\) remaining nine-sets. A nine-set has 36 pairs in 15 difference classes, hence at least 27 collisions by convexity and at least nine planes since each plane accounts for three. Each plane spoils five different five-sets. Distinct two-dimensional affine planes intersect in at most two points, so their union has at least six points and no five-set contains two planes. Capacity is at most \(126-45=81\). Now \(20\cdot81<1848\), impossible.

Consequently \(C(17,9,5)\ge66\) and \(C(18,10,6)\ge\lceil18\cdot66/10\rceil=119\). Every point in an \((18,10,6)\) covering has a \((17,9,5)\) link of size at least 66, so the point degrees sum to at least 1188. Even 118 blocks would supply only 1180 incidences. Iterating the same incidence bound yields \(C(19,11,7)\ge206\) and \(C(20,12,8)\ge344\).

\section{The row weights}\label{the-row-weights}

Here we establish the weight bounds.

Each affinely independent four-set spans just one affine hyperplane. In a row \(R\) of size \(k\), a hyperplane containing \(h\) of its points contributes \(w(k-h)\) for each independent four-set in that intersection. For \(h=4,5,6,7,8\) their counts are at most 1, exactly 4,12,28,56 respectively. Indeed the dependent fours in the binary affine three-space are its 14 planes. A point is on seven planes, a pair on three, and a triple on one. Inclusion-exclusion on the deleted points gives these counts. For the 15 parallel pairs of hyperplanes with splits \(h\) and \(k-h\), the sum of squared differences \((2h-k)^2\) is \(k(16-k)\). To see this, sum squares of character sums over \(R\), obtaining \(16k\) by orthogonality, then subtract the constant contribution \(k^2\).

For a nine-set the split types \((4,5)\), \((3,6)\), \((2,7)\), \((1,8)\) contribute at most 16,24,56,56 respectively. If the last three frequencies are \(c\),\(b\),a, then \(c+3b+6a=6\). Two hyperplanes each containing seven points of \(R\) would together contain at least ten, so \(b\le1\). For \(b=0\) the upper bound is at most 288. If \(b=1\), we have \(c=3\) and eleven \((4,5)\) splits, budgeting 304 units on \(28+3\cdot12+11\cdot5=119\) independent fours. In fact \(R\) contains exactly ten planes, seven within the seven-point side and three using both outside points. Indeed an affine two-plane meets an affine hyperplane in zero, two or four points. The difference of these two points partitions the hyperplane into four pairs, three of which survive. Thus \(R\) has 116 independent fours. The three missing contributions come from four-point sides and each costs four units, reducing the bound to 292.

For an eight-set that is not a hyperplane let \(p_i\) count directions with larger side \(i\), for \(i=4,5,6,7\). The weight contributions per split are at most 6,8,24,28. We have \(p_5+4p_6+9p_7=16\). Substitution bounds weight by \(122+10p_6+4p_7\), at most 144 except when \(p_6\) is three or four and \(p_7\) zero. For three, \(p_5=4\) and \(p_4=8\). The cap 152 budgets 68 independent fours. Among the 28 pairs of points, the 15 difference classes give at least 13 pair collisions and hence at least five planes. Thus there are at most 65 independent fours. Each lost four comes from a four-point side and costs three units, leaving at most 143. For four, \(p_5=0\) and \(p_4=11\). The cap 162 budgets 70 independent fours. Every hyperplane intersection has even size, so the sum of the eight vectors is zero (test every coordinate). Planes in the eight-set consequently come in complementary pairs, giving at least six planes. The weight is at most \(162-18=144\).
\hfill$\square$

\section*{Acknowledgement}
OpenAI ChatGPT and Codex developed the argument, ran arithmetic and
finite-configuration checks, reviewed the proofs and drafted the text
under the author's direction. The manuscript is a mathematical proof
and does not depend on those computations.


\begin{thebibliography}{9}
\bibitem{C} A. Castro Puertas, Covering designs with half-size blocks from binary affine spaces,
\href{https://hexagonmath.org/2612.02329v1}{Hexagon 2612.02329v1} (2026).
\bibitem{D} E. Dwares, Binary affine coverings with one extra block,
\href{https://hexagonmath.org/2612.07279v1}{Hexagon 2612.07279v1} (2026).
\bibitem{G} A. Gippini Requeijo, Links of minimum degree and exact covering numbers,
\href{https://arxiv.org/abs/2610.31696}{arXiv:2610.31696} (2026).
\bibitem{GKP} D. M. Gordon, G. Kuperberg and O. Patashnik, New constructions for covering designs,
\href{https://doi.org/10.1002/jcd.3180030404}{\emph{J. Combin. Des.} \textbf{3}} (1995), 269--284.
\bibitem{HHS} J. Hall, D. Horsley and D. R. Stinson, Bounds on data limits for all-to-all comparison from combinatorial designs,
\href{https://doi.org/10.1007/s10623-024-01418-6}{\emph{Des. Codes Cryptogr.} \textbf{92}} (2024), 2863--2879.
\bibitem{LJ} D. M. Gordon, La Jolla Coverings Repository, version 1.2.1 (10 November 2026),
\href{https://doi.org/10.5281/zenodo.24119701}{doi:10.5281/zenodo.24119701}.
\bibitem{M} A. Morello, Completing the hyperplane covering on several groups of points,
\href{https://hexagonmath.org/2612.09545v1}{Hexagon 2612.09545v1} (2026).
\bibitem{S} J. Sch\"onheim, On coverings, \href{https://doi.org/10.2140/pjm.1964.14.1405}{\emph{Pacific J. Math.} \textbf{14}} (1964), 1405--1411.
\end{thebibliography}
\end{document}